\documentclass[11pt,reqno]{amsart}
\usepackage{amssymb,mathtools,mathrsfs,booktabs,needspace}
\usepackage{tikz}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.2in,textheight=9in,centering]{geometry}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={Extremal Algebra Homomorphisms in Fusion Categories},
  pdfauthor={Ce Shen},pdfkeywords={fusion category, algebra homomorphism,
  Frobenius-Perron dimension, fiber functor, fixed algebra, Galois correspondence},
  pdfsubject={Algebra objects in fusion categories}}
\usepackage{bookmark}
\renewcommand{\arraystretch}{1.15}
\newtheorem{major}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\numberwithin{equation}{section}

\newcommand{\C}{\mathcal C}
\newcommand{\D}{\mathcal D}
\newcommand{\E}{\mathcal E}
\newcommand{\M}{\mathcal M}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\one}{\mathbf 1}
\newcommand{\id}{\mathrm{id}}
\newcommand{\vct}{\mathrm{Vec}}
\newcommand{\alg}{\mathrm{alg}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexag}[1]{\href{https://hexagonmath.org/#1}{Hexagon:#1}}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\Zl}{Z_{\mathrm l}}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\FP}{FPdim}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\Rep}{Rep}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\Free}{Free}
\DeclareMathOperator{\add}{add}
\newcommand{\Maps}{\Hom_{\alg}}
\newcommand{\Gal}{\Aut_{\alg}}
\newcommand{\iHom}{\underline{\mathrm{Hom}}}
\newcommand{\iEnd}{\underline{\mathrm{End}}}
\newcommand{\idx}[2]{[#1:#2]}
\newcommand{\cat}[1]{\langle #1\rangle}

\makeatletter
\renewcommand{\@setauthors}{%
  \begin{center}
    {\small\scshape\authors\par}
    \vspace{4pt}
    \footnotesize
    \def\address##1##2{##2\par}
    \def\email##1##2{\href{mailto:##2}{\texttt{##2}}\par}
    \addresses
  \end{center}
  \global\let\addresses\@empty
}
\makeatother

\title[Extremal Algebra Homomorphisms]{Extremal Algebra Homomorphisms\\ in Fusion Categories}
\author[Ce Shen]{\href{https://orcid.org/0000-0002-3549-1757}{Ce Shen}}
\address{Beijing Institute of Mathematical Sciences and Applications (BIMSA)\\
  Huairou District, Beijing 101408, China}
\email{shence@bimsa.cn}
\date{December 17, 2026}

\begin{document}

\begin{abstract}
Let $m$ count the unital algebra homomorphisms from a separable
algebra $A$ to a connected separable algebra $B$ in a complex
fusion category, and write $\lambda=\FP(A)$. We prove that these
homomorphisms are linearly independent and establish the sharp
alternative
\[
 \lambda=m\qquad\text{or}\qquad
 \lambda\ge f(m)=\frac{m+2+\sqrt{m^2+4}}2 .
\]
We characterize the restriction graph at $\lambda=f(m)$ and
realize it for all odd $m>0$ and for $m=0,2,4,6,8,10$.
At $\lambda=m$ the maps generate a minimal target determined by
a fiber functor on the tensor subcategory generated by $A$.
Even in a finite tensor category, this equality forces that
subcategory to be semisimple.

When $A$ is connected, we establish a fixed-point theorem and a Galois
correspondence without assuming braiding, commutativity or unitarity.
For $H\le\Gal(A)$ of order $h$, restriction to $A^H$ gives
$\lambda=m$, $\lambda=m+h$
or $\lambda\ge h f(m/h)$. At $\lambda=m+h$ we classify the
equivariant endomorphism algebras in terms of projective
representations of subgroups of $H$ and realize every case.
\end{abstract}

\maketitle

\section{Introduction and main results}
Given two algebra objects $A$ and $B$ in a fusion category, how many
algebra homomorphisms $A\to B$ can there be? We study how the
Frobenius--Perron dimension and symmetries of $A$ constrain this
number and what attaining the maximum tells us about $B$.

For example, let $W$ be a finite group, $S$ a finite $W$-set and
$J\le W$ a subgroup. Algebra maps $\CC^S\to\CC^{W/J}$ in $\Rep(W)$
correspond to $W$-equivariant maps $W/J\to S$ and hence to points
of $S^J$. Since every nontrivial $J$-orbit has at least two points,
the count is either the source dimension $|S|$ or at most $|S|-2$.

What replaces this gap when dimensions need not be integers?
What does equality tell us about the tensor category generated by $A$?

Unless otherwise stated, $A,B$ are separable algebras in a complex
fusion category $\C$ and $B$ is connected, meaning that
$\dim\Hom_{\C}(\one,B)=1$. All algebras are nonzero and all algebra
maps are unital. Write $|V|=\FP_{\C}(V)$ for objects and $|H|$ for
group orders. Let $\D=\cat{A}$ be the fusion subcategory generated
by $A$ and set
\begin{equation}\label{eq:data}
 m=\#\Maps(A,B),\qquad d=\dim_{\CC}\Hom_{\C}(A,B),\qquad
 \lambda=|A|.
\end{equation}
In the restriction matrix $F$, $m$ counts distinguished columns
and the linear dimension $d$ is a squared row norm. The source
dimension $\lambda$ is the spectral radius of $FF\tr$. Equality
$m=\lambda$ yields a fiber functor on $\D$ and forces $\D$ to be
semisimple even in the finite tensor setting. A Galois correspondence
for fixed algebras refines the gap under source symmetries.

\subsection{The restriction-matrix principle}
The key observation turns a nonlinear counting problem into a spectral
problem for a nonnegative integral matrix. A unit-preserving morphism
$a\colon A\to B$ is an algebra map precisely when
\[
 a\circ\mu_A=\mu_B\circ(a\otimes a).
\]
Each solution gives a left $A$-action on the regular right module
$r=B_B$ by multiplication through $a$. Conversely, restricting such
an action to the unit of $B$ recovers the algebra map.

Index the rows of $F$ by simple right $B$-modules $x$ and its columns
by simple $(A,B)$-bimodules $P$, up to isomorphism. Let $U$ forget
the left action and put $F_{x,P}=[UP:x]$, the multiplicity of $x$
in $UP$. Let $N_A$ be the matrix of tensoring on the left by $A$.
By Theorem~\ref{lem:gram},
\begin{equation}\label{eq:principle}
 N_A=FF\tr,\qquad m=\#\{P:F_{\bullet,P}=e_r\},\qquad
 d=(N_A)_{rr},\qquad \lambda=\rho(N_A).
\end{equation}
Here $\rho$ denotes spectral radius. The column of $P$ equals the
unit vector $e_r$ precisely when $UP\simeq r$. Since $r$ is simple,
the resulting left action on $r$ is independent of this identification.

\begin{major}[Sharp spectral gap]\label{main:A}
The algebra maps $A\to B$ are linearly independent and
\[
 m\le d\le\lambda,\qquad m=d\ \Longleftrightarrow\ m=\lambda.
\]
If $m<\lambda$, then
\begin{equation}\label{eq:root}
 \lambda\ge f(m),\qquad f(u)=\frac{u+2+\sqrt{u^2+4}}2 \quad(u\ge0).
\end{equation}
Equality is attained with connected sources for every
$m\in\mathscr S=\{0,2,4,6,8,10\}\cup\{1,3,5,\ldots\}$.
\end{major}

For integral $\lambda$ we recover $m=\lambda$ or $m\le\lambda-2$.
In general the positive difference $f(m)-m=1+2/(\sqrt{m^2+4}+m)$
tends to one along the odd orders.

At $\lambda=f(m)$ the component of $r$ in the bipartite restriction
graph of $F$ has just two right modules, $s$ and $r$. In that order
the corresponding blocks of $F$ and $N_A$ are
\begin{equation}\label{eq:extremal-matrices}
 F_0=\left(\begin{array}{c|ccc}
  1&0&\cdots&0\\1&1&\cdots&1
 \end{array}\right),\qquad
 F_0F_0\tr=\begin{pmatrix}1&1\\1&m+1\end{pmatrix}.
\end{equation}
The first column joins $s$ to $r$ through the bimodule $P_0$.
The remaining columns $P_1,\ldots,P_m$ correspond to the $m$
algebra maps (Figure~\ref{fig:star}).
The larger eigenvalue of $F_0F_0\tr$ is exactly $f(m)$.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,edge/.style={line width=.55pt},
  module/.style={circle,fill=black,inner sep=2.5pt},
  bimodule/.style={circle,draw,fill=white,line width=.6pt,inner sep=2.5pt}]
 \coordinate (r) at (0,0);
 \foreach \i/\y in {1/1.05,2/.35,3/-.35,4/-1.05}{
   \draw[edge] (r) -- (2.05,\y) node[bimodule,label=right:$P_{\i}$] {};
 }
 \draw[edge] (r) -- (-4,0);
 \node[module,label=below:$r$] at (r) {};
 \node[bimodule,label=below:$P_0$] at (-2,0) {};
 \node[module,label=below:$s$] at (-4,0) {};
 \node[font=\small] at (3.95,0) {Algebra maps};
 \node[font=\small] at (-2,.57) {Additional bimodule};
\end{tikzpicture}
\caption{The extremal restriction graph for $m=4$. Open vertices
are simple bimodules and filled vertices are simple right modules.}
\label{fig:star}
\end{figure}

For $m=0$ only the first column remains. For $m>0$ we have
$A\simeq\one\oplus X$, and $s,r$ give a rank-two module category for $\D$
(Corollary~\ref{cor:extreme}). Section~\ref{sec:sharp} realizes
the $m$ leaves by varying the right action on a simple left module.
Our companion paper~\cite{QF} studies reconstruction from this action,
writing $m$ for the multiplicity $[Xr:r]$ and $n$ for the number of
left $A$-actions on $r$. At the irrational endpoint both equal the
map count in \eqref{eq:data}.

\subsection{Rank one at the absolute maximum}
The sum $B_{\D}$ of the isotypic components of $B$ in $\D$ is the
largest subalgebra of $B$ lying in $\D$. A fiber functor is a
faithful exact $\CC$-linear strong tensor functor to finite-dimensional
vector spaces. For a fiber functor $T\colon\D\to\vct$, let
$R_T=T^R(\CC)$ be its \emph{right-adjoint algebra}, with multiplication
induced by the lax monoidal structure of the right adjoint $T^R$.

\begin{major}[Fiber functor recognition]\label{main:B}
The equality $d=\lambda$ holds precisely when $B_{\D}\simeq R_T$
as algebras for a fiber functor $T$ on $\D$. In this case
$m=\lambda$ precisely when $T(A)$ is commutative.

At $m=\lambda$, the images of all maps generate $B_{\D}$. It has
dimension $\FP(\D)$ and is the unique smallest subalgebra of $B$
attaining the maximum. Minimal targets up to isomorphism correspond
to tensor isomorphism classes of fiber functors on $\D$ taking $A$
to a commutative algebra.
\end{major}

The equality $d=\lambda$ makes $A\otimes r$ a sum of copies of $r$.
The resulting action on the additive category generated by $r$
gives $T$. The maps then become the characters of $T(A)$. Even in
the absence of ambient semisimplicity the count has a consequence
for every object built from $A$.

\begin{major}[Semisimplicity criterion]\label{main:C}
Let $\C$ be a finite tensor category over $\CC$, $A$ a separable
algebra and $B$ a connected algebra. If $\#\Maps(A,B)=|A|$, then
the full tensor subcategory generated by $A$ under sums and
subquotients is fusion. In particular, if $A$ tensor-generates
$\C$, then $\C$ is semisimple.
\end{major}

The proof uses joint evaluation on $r$ to recover a fiber functor.
Separability forces the matrix of the reconstructed coaction on
$\CC^m$ to have inverse its transpose. The generating hypothesis
then makes the antipode involutive.

\subsection{Symmetry and restriction}
In the opening example, if $S$ is transitive then its equivariant
automorphisms act freely on $S^J$ and on its complement. Return to
the fusion setting and suppose that $A$ is also connected. Fix a
subgroup $H$ of source automorphisms and write
\[
\begin{gathered}
 H\le\Gal(A),\qquad h=|H|,\qquad K=A^H,\qquad
 q=m/h,\qquad n=\#\Maps(K,B),\\
 u=\#\{b\in\Maps(K,B): b\text{ does not extend to }A\}.
\end{gathered}
\]
The fixed algebra $K$ is connected separable with $|K|=\lambda/h$.
Its pointwise stabilizer in $\Gal(A)$ is $H$. The assignment
$J\mapsto A^J$ gives an
inclusion-reversing bijection between subgroups of $H$ and
intermediate algebras $K\subseteq P\subseteq A$
(Theorems~\ref{thm:fixed} and~\ref{thm:galois}).

\smallskip\noindent
\textbf{Deficit decomposition identity.}
Each nonempty fiber of restriction is a free transitive $H$-set
(Proposition~\ref{prop:restrict}). Thus $q=n-u$ counts the
extendible maps. Subtracting $q$ from $|K|$ gives
\begin{equation}\label{eq:decomposition}
 \boxed{\displaystyle
 \frac{\lambda-m}{h}
 =\underbrace{u}_{\text{nonextendible maps}}
 +\underbrace{\bigl(|K|-n\bigr)}_{\text{deficit on the fixed algebra}}.}
\end{equation}
The first term counts failures of extension. The second is subject
to the spectral gap of Theorem~\ref{main:A}, so it is either zero or
at least $f(n)-n>1$. Thus $\lambda=m+h$ forces $u=1$ and $n=|K|$.
Now $n=q+1$, and Theorem~\ref{main:B} supplies a fiber functor on
$\cat{K}$ taking $K$ to $\CC^{q+1}$.

To describe the first gap, consider the ordinary endomorphism algebra
\[
 E=\End_{A\text{-}B}(A\otimes B),\qquad \dim_{\CC}E=d
 \quad\text{by \eqref{eq:blocks}}.
\]
Conjugation by $g\otimes\id_B$ defines the action of $g\in H$ on $E$.
Maximality on $K$ gives $\dim_{\CC} E^H=q+1$ by \eqref{eq:invdim}.
The $q$ orbits of maps account for $q$ dimensions, leaving one
further orbit of simple blocks. The stabilizer of a block in this
orbit acts by conjugation through an irreducible projective
representation.

\Needspace{20\baselineskip}
\begin{major}[Symmetry-refined extremality]\label{main:D}
Let $A$ be connected and $H\le\Gal(A)$.
\renewcommand{\theenumi}{\roman{enumi}}
\renewcommand{\labelenumi}{(\theenumi)}
\begin{enumerate}
\item\label{main:D-gap} \textup{Symmetry-refined gap.}
One has $h\mid m$, and exactly one of the following holds.
\[
 \lambda=m,\qquad \lambda=m+h,\qquad \lambda\ge h f(q).
\]
The middle case occurs precisely when $n=|K|$ and $u=1$.

\item\label{main:D-class} \textup{Classification at the first gap.}
At $\lambda=m+h$ we have $H=\Gal(A)$, $h>1$, and an isomorphism
of $H$-algebras
\begin{equation}\label{eq:headline}
 E\simeq (\CC^H)^{\times q}\times\Ind_J^H\End_{\CC}(V)
\end{equation}
for a nontrivial subgroup $J\le H$ and an irreducible projective
$J$-module $V$. Since $\dim_{\CC} E=d$, this gives
\begin{equation}\label{eq:spectrum}
 d-m=[H:J](\dim V)^2 .
\end{equation}

\item\label{main:D-sharp} \textup{Sharpness and realization.}
Every choice of $H,J,V$ in \textup{(\ref{main:D-class})} occurs
for every integer $q\ge0$. At this gap $d=\lambda$ is attainable
exactly when $H$ contains $C_p\times C_p$ for some prime $p$.

For every finite $H$ and $q\in\mathscr S$ the endpoint $\lambda=h f(q)$ is attained.
One can take $H=\Gal(A)$ unless $q=0$ and $h=1$, in which case
$\Gal(A)\simeq C_2$ is forced.
\end{enumerate}
\end{major}

The first factor in \eqref{eq:headline} records the orbits of maps
and is omitted if $q=0$. The possible values of $d-m$ are $1,2$
for $C_4$ and $1,2,4$ for $C_2^2$.

For $H=\Gal(A)$, $q$ counts copies of $A$ in $B$. This also bounds
the number of condensable subalgebras of a given type in braided
fusion categories (Corollary~\ref{cor:subalgebras}).

\subsection{Relation to earlier work}
Azzouz, Ghosh and Palcoux \cite[Theorems 6.1 and 6.2]{AGP} bound the
number of inner-conjugacy classes of algebra maps from a separable
source in a Hom-finite linear monoidal category. For connected targets
the classes are singletons and Proposition~\ref{prop:orth} gives a
linear bound. The column count arose in the Morita classification
problem of He, Liu and Palcoux \cite{HLP}, as developed in \cite{CatLib}.

Pauwels \cite[Sections 4--6]{Pau} counts maps of commutative separable
rings in symmetric monoidal categories via split factors after scalar
extension, obtaining a degree bound, a torsor property and minimal
splitting rings. For a transitive set the degree of its permutation
ring is its cardinality \cite[Proposition 10.3]{Pau}. See Huang and Li
\cite[Theorems 3.10 and 3.18]{HL} for Galois closures of covers.
Here bimodules let us dispense with commutativity and braiding.

Reconstruction from a rank-one module category goes back to
Ostrik \cite{O}. For absorbing monoids and fiber functors see
M\"uger and Tuset \cite[Proposition 3.2 and Lemma 3.7]{MT},
and for central algebras see Brugui\`eres and Natale
\cite[Corollary 5.10]{BN}. For full multiplicity of ergodic
coactions see \cite{BDV}. Ghosh and Palcoux \cite[Theorem 1.1]{GP}
reconstruct a fiber functor from a connected tensor-generating
algebra of depth at most two. In Theorem~\ref{main:B}, $A$ generates
$\D$ and $B_{\D}$ realizes the fiber functor. For connected $A$,
equality $m=\lambda$ gives a permutation algebra in the sense of
\cite{Pal} with coefficients of a quantum permutation action \cite{Bic,BBN}.

For fixed algebras in monoidal categories see \cite[Section 3]{BFRS}.
Bischoff and Davydov \cite{BD} study maximal symmetry for \'etale
algebras in braided fusion categories. Dong, Ng, Ren and Xu
\cite{DNRX} give a categorical orbifold theory for condensable
algebras. Greenough \cite{Gre} treats recognition, intermediate
algebras and Galois closure in the braided \'etale setting.
Theorem~\ref{thm:fixed} realizes $A^H$ as an internal end over
$A\rtimes H$. See also the fixed-point correspondence of Izumi,
Longo and Popa \cite{ILP} and the subfactor interpretations in
\cite{GS,JP}.

\subsection*{Organization}
Sections~\ref{sec:maps}--\ref{sec:sharp} prove Theorem~\ref{main:A},
Sections~\ref{sec:max} and~\ref{sec:finite} treat equality
(Theorems~\ref{main:B} and~\ref{main:C}), and
Sections~\ref{sec:fixed}--\ref{sec:first} develop the Galois
correspondence and prove Theorem~\ref{main:D}.

\section{Algebra maps and restriction matrices}\label{sec:maps}

We count algebra maps by identifying their columns in a restriction
matrix for bimodules. This matrix also recovers the dimension of
the source from the action on right modules.

\subsection{Algebra maps and actions}
We suppress associativity and unit isomorphisms. For an algebra $A$,
write $\mu_A$ for multiplication and $\eta_A$ for the unit. Separability
means that $\mu_A$ has an $A$-bimodule section. Write $\C_B$ for the
category of right $B$-modules and $ {}_A\C_B$ for the category of
$(A,B)$-bimodules. In the fusion setting these categories are finite
semisimple for separable algebras. We use the free-module adjunction
and the equivalence between module categories and modules over internal
ends in the conventions of \cite[Chapter 7]{EGNO}.

A map from a connected separable algebra $P$ to a nonzero algebra
is monic. It is a nonzero map of right $P$-modules from the simple
regular module, with the target action defined by restriction.
In particular an endomorphism of a connected separable algebra is
an automorphism.

For the regular right module $r=B_B$, restriction along $\eta_B$
identifies $\End_B(r)$ with $\Hom_{\C}(\one,B)$. Thus $\End_B(r)=\CC$
for connected $B$. For an algebra map $a\colon A\to B$ put
\begin{equation}\label{eq:rho}
 \rho_a=\mu_B(a\otimes\id_B)\colon A\otimes r\longrightarrow r .
\end{equation}
This defines a left $A$-action on $r$ by right $B$-linear morphisms.
Conversely any such action $\alpha$ gives an algebra map
$\alpha(\id_A\otimes\eta_B)$. The module axioms and right $B$-linearity
show that the constructions are inverse. Write $r_a$ for the resulting
bimodule. For distinct maps $a,b$, we have
\begin{equation}\label{eq:intertwiner}
 \Hom_{A\text{-}B}(r_a,r_b)=0 .
\end{equation}
Indeed a nonzero intertwiner would be a nonzero scalar on $r$, forcing
$\rho_a=\rho_b$.

\begin{prop}[Independence]\label{prop:orth}
Let $A$ be a separable algebra in a linear monoidal category over a
field $k$, and suppose $\End_B(r)=k$. Then distinct unital algebra
maps $A\to B$ are linearly independent.
\end{prop}
\begin{proof}
Choose a bimodule section $\sigma$ of $\mu_A$ and put
$e=\sigma\eta_A$. The two identities for the separability element are
\[
 \mu_A e=\eta_A,\qquad
 (\mu_A\otimes\id_A)(\id_A\otimes e)
 =(\id_A\otimes\mu_A)(e\otimes\id_A).
\]
Consider the morphism
\[
 \sigma_a=(\id_A\otimes\rho_a)(e\otimes\id_r)
 \colon r_a\longrightarrow A\otimes r .
\]
It is left $A$-linear by the second identity and right $B$-linear
by \eqref{eq:rho}. The first identity gives $\rho_a\sigma_a=\id_r$.
Since $\rho_b\sigma_a$ is an intertwiner, \eqref{eq:intertwiner} gives
$\rho_b\sigma_a=\delta_{ab}\id_r$. A linear relation among algebra maps
induces the same relation among their actions by \eqref{eq:rho}.
Precomposing with the individual $\sigma_a$ kills all coefficients but one.
\end{proof}

For comparison, in the Hom-finite setting of \cite[Theorem 6.2]{AGP}
with connected target and at least one map, the bound there is
$2^{\min(d-1,c)}$, where $c=\dim\Hom(A\otimes A,B)$. Since $\mu_A$
is split epic, $c\ge d$. Proposition~\ref{prop:orth} gives $m\le d$,
which improves this estimate for $d\ge3$. This argument uses neither
rigidity nor a finiteness condition on the ambient category.

\begin{prop}[Joint evaluation]\label{prop:joint}
Let $\C$ be a finite tensor category over $\CC$, let $B$ be connected,
and suppose either that $A$ is separable or that $r$ is simple.
Then $m$ is finite, $m\le\lambda$, and the bimodule morphism
\begin{equation}\label{eq:joint}
 \Phi\colon A\otimes r\longrightarrow
 \bigoplus_{a\in\Maps(A,B)}r_a,\qquad \Phi_a=\rho_a ,
\end{equation}
is epic. It is an isomorphism if and only if $m=\lambda$. The algebra
maps are linearly independent under either hypothesis.
\end{prop}
\begin{proof}
Use first a finite subset of the maps. For separable $A$ the sections
above split the joint evaluation. If $r$ is simple, the $r_a$ are
pairwise nonisomorphic simple bimodules by \eqref{eq:intertwiner}.
A proper subobject of their direct sum is killed by one of its
projections, whereas each component of $\Phi$ is nonzero.

The forgetful functor to $\C$ is exact. Taking Frobenius--Perron
dimensions bounds the size of the subset by $|A|$, since $|B|>0$.
Thus the full sum is finite. An epimorphism between objects of the
same dimension is an isomorphism by additivity and positivity.
A linear combination of the $\rho_a$ vanishing after forgetting
the actions would give the same linear combination of the underlying
projections vanishing on the image. This proves independence.
\end{proof}

\subsection{The restriction matrix}
Return to the fusion category $\C$, with $A,B$ separable and $B$
connected. Then $r$ is simple by semisimplicity. Let $x,y$ range over
representatives of the simple right $B$-modules and $P$ over those
of the simple $(A,B)$-bimodules. Write $U$ for the functor forgetting
the left action and $[Y:x]$ for the multiplicity of $x$ in $Y$.
The restriction matrix $F$, action matrix $N_A$ and dimension vector
$w$ are given by
\begin{equation}\label{eq:FG}
 F_{x,P}=[UP:x],\qquad
 (N_A)_{xy}=[A\otimes y:x],\qquad
 w_x=|x|.
\end{equation}

\begin{theorem}[Restriction-matrix principle]\label{lem:gram}
The matrices and vector in \eqref{eq:FG} satisfy
\[
 N_A=FF\tr,\quad N_Aw=\lambda w,\quad \rho(N_A)=\lambda,\quad
 (N_A)_{rr}=d,\quad m=\#\{P:F_{\bullet,P}=e_r\},
\]
where $e_r$ is the standard basis vector indexed by $r$.
\end{theorem}
\begin{proof}
The left adjoint of $U$ is $\Free_A(y)=A\otimes y$. Adjunction gives
$[\Free_A(y):P]=F_{y,P}$, so the matrix of $U\Free_A$ is
$N_A=FF\tr$. Taking dimensions in \eqref{eq:FG} gives
$N_A\tr w=\lambda w$. Since $N_A$ is symmetric and $w>0$,
Perron--Frobenius gives $\rho(N_A)=\lambda$. Right freeness gives
\[
 \Hom_B(A\otimes r,r)\simeq\Hom_{\C}(A,B),
\]
so $(N_A)_{rr}=d$. A column equal to $e_r$ gives an action on $r$ after
choosing an isomorphism $UP\simeq r$. Any other choice differs
by a scalar, which leaves the action unchanged. Equations
\eqref{eq:rho} and \eqref{eq:intertwiner} now give the bijection.
\end{proof}

Repeated columns count separately. Decomposing $\Free_A(r)$ gives
\begin{equation}\label{eq:blocks}
 E=\End_{A\text{-}B}(\Free_A(r))
 \simeq\prod_{P:F_{r,P}>0}M_{F_{r,P}}(\CC),\qquad
 d=\dim_{\CC}E=\sum_P F_{r,P}^2 .
\end{equation}
Each map gives a scalar block, but a scalar block gives a map only if
the corresponding column vanishes away from $r$.

\subsection{Internal ends and their dimensions}
For a finite semisimple $\C$-module category $\M$ we underline
internal Homs and ends. Thus $\Hom_{\M}(y,z)$ is a vector space,
whereas $\iHom_{\M}(y,z)$ is the object of $\C$ characterized by
\[
 \Hom_{\C}(V,\iHom_{\M}(y,z))\simeq\Hom_{\M}(V\otimes y,z)
 \qquad(V\in\C).
\]
Composition makes $\iEnd_{\M}(y)=\iHom_{\M}(y,y)$ an algebra in $\C$.
For simple $y$ this algebra is connected and separable. Indeed, module
reconstruction identifies the summand generated by $y$ with the
category of right modules over this algebra, taking $y$ to the
regular module \cite[Theorem 1]{O}. Over $\CC$, semisimplicity of
that module category implies separability by
\cite[Theorem 2.5.4 and Corollary 2.6.9]{DSPS}. Equivalently,
the category of bimodules is semisimple by \cite[Theorem 2.16]{ENO},
so multiplication splits there. Thus Theorem~\ref{lem:gram} with
$B=\iEnd_{\M}(y)$ counts left $A$-actions on $y$.

\begin{lemma}[Dimension of an internal end]\label{lem:intdim}
Let $S$ be a separable algebra with $\C_S$ indecomposable, and let
$y$ be a simple right $S$-module. Its internal end is connected
separable and
\begin{equation}\label{eq:intdim}
 |\iEnd_{\C_S}(y)|=|y|^2/|S|,
\end{equation}
where the dimensions on the right are computed in $\C$.
\end{lemma}
\begin{proof}
The assertion on the algebra follows from module reconstruction.
Choose simple representatives $y_i$ of $\C_S$, put $v_i=|y_i|$
and let $N_V$ be the matrix of the action of $V\in\C$. Put
\[
 N_{\mathrm{reg}}=\sum_{V\in\Irr(\C)}|V|N_V .
\]
Rigidity gives $N_{V^*}=N_V\tr$, so $N_{\mathrm{reg}}$ is symmetric.
The regular element of the fusion ring gives
$N_{\mathrm{reg}}^2=\FP(\C)N_{\mathrm{reg}}$, and taking dimensions
gives $N_{\mathrm{reg}}v=\FP(\C)v$. All entries are positive
since indecomposability connects any two simples by an action
path, which can be composed by tensoring. Perron--Frobenius and
the quadratic relation imply that $N_{\mathrm{reg}}$ has rank one.

On the other hand, free adjunction gives
$[V\otimes S:y_i]=[y_i:V]$ where on the right we forget the
$S$-action. It follows that
\[
 \sum_i v_i^2
 =\sum_{V\in\Irr(\C)}|V|\sum_i[V\otimes S:y_i]v_i
 =\FP(\C)|S|.
\]
Consequently $N_{\mathrm{reg}}=vv\tr/|S|$. Its diagonal entry at $y$ is the
dimension of the internal end by the representing property.
\end{proof}

\section{The sharp spectral gap}\label{sec:gap}

The \emph{restriction graph} is bipartite, with $F_{x,P}$ edges
between $x$ and $P$. The \emph{action graph} joins distinct simple
right modules $x,y$ when $(N_A)_{xy}>0$, equivalently when they have a
common neighbor in the restriction graph. Both graphs have
distinguished vertex $r$. We call $r$ \emph{isolated} if it has no
neighbor in the action graph. The diagonal entries of $N_A$ are
at least one because the unit is a summand of $A$.

\begin{theorem}\label{thm:gap}
If $r$ is isolated, then
\begin{equation}\label{eq:isolated}
 \lambda=d=m+\sum_{a\ge2}a^2t_a,\qquad
 t_a=\#\{P:F_{\bullet,P}=a e_r\}.
\end{equation}
Otherwise $m+1\le d<\lambda$ and
\begin{equation}\label{eq:gap}
 (\lambda-d)(\lambda-1)\ \ge\ \sum_{x\ne r}(N_A)_{xr}^2\ \ge\ 1 .
\end{equation}
For $m<\lambda$ one has $\lambda\ge f(m)$, with equality exactly when
the block of $N_A$ on the component of $r$ in the action graph,
with $r$ last, is
\begin{equation}\label{eq:two}
 \begin{pmatrix}1&1\\1&m+1\end{pmatrix}.
\end{equation}
\end{theorem}
\begin{proof}
Since $w>0$, the equation at $r$ gives $d\le\lambda$ with equality
exactly when $r$ is isolated. In that case nonnegativity of $F$ implies
that every column meeting $r$ is supported there, proving
\eqref{eq:isolated}.

Otherwise a column with positive entries both at $r$ and elsewhere
contributes at least one to \eqref{eq:blocks} in addition to the
$m$ unit columns. Put $c_x=(N_A)_{xr}$ for $x\ne r$. By symmetry,
\[
 (\lambda-d)w_r=\sum_{x\ne r}c_xw_x,\qquad
 (\lambda-1)w_x\ge c_xw_r\quad(x\ne r).
\]
Substitution proves \eqref{eq:gap}. In particular
$(\lambda-m-1)(\lambda-1)\ge1$, and the larger root of the associated
quadratic is $f(m)$. If $r$ is isolated and $m<\lambda$, then
$\lambda\ge m+4>f(m)$.

At $\lambda=f(m)$ we have
\[
 1\le\sum_{x\ne r}c_x^2\le(\lambda-d)(\lambda-1)
 \le(\lambda-m-1)(\lambda-1)=1 .
\]
Thus $d=m+1$ and there is a unique neighbor $s$, with $c_s=1$.
Equality in the substitution at $s$ gives $(\lambda-1)w_s=w_r$,
so $(N_A)_{ss}=1$ and $s$ has no further neighbor.
Conversely the larger eigenvalue in
\eqref{eq:two} is $f(m)$, and the restriction of $w$ is positive.
\end{proof}

\begin{proof}[Proof of the inequalities in Theorem~\ref{main:A}]
Independence follows from Proposition~\ref{prop:orth}. If $m=d$,
equation~\eqref{eq:blocks} leaves only the $m$ unit columns at $r$.
Thus $r$ is isolated and $\lambda=m$. The converse follows from
$m\le d\le\lambda$. Theorem~\ref{thm:gap} gives the gap.
\end{proof}

The adjacency matrix of the restriction graph has off-diagonal
blocks $F,F\tr$ and spectral radius $\sqrt{\lambda}$. If $r$ is
not isolated in the action graph, the restriction graph contains
the $m$ leaves at $r$ and a path of length two from $r$ to another
right module. Together they form a star with one extended arm
whose squared norm is $f(m)$, in agreement with \cite[(4)]{Shin}.

\begin{cor}[Deficits at linear equality]\label{cor:squares}
If $d=\lambda$, then $\lambda-m\in4\ZZ_{\ge0}+9\ZZ_{\ge0}$.
Every such difference occurs for every prescribed $m\ge0$,
apart from $m=0$ and zero difference, if the source may be
disconnected.
\end{cor}
\begin{proof}
In \eqref{eq:isolated} each even square is divisible by four,
and every odd square at least nine differs from nine by a
nonnegative multiple of four. Conversely take $B=\CC$ in $\vct$
and let $A$ be the product of $m$ scalar factors, $u$ copies of
$M_2(\CC)$ and $v$ copies of $M_3(\CC)$. Only the scalar factors
give characters, and $d=\lambda=m+4u+9v$.
\end{proof}

\begin{cor}[The rank-two endpoint]\label{cor:extreme}
Suppose $\lambda=f(m)$ and let $s$ be the unique neighbor of $r$
in the action graph. The columns of $F$ meeting the block
\eqref{eq:two} are one copy of $e_s+e_r$ and $m$ copies of $e_r$.

Assume further that $m>0$. Then $A\simeq\one\oplus X$ with $X$
simple and self-dual. Put $t=|X|$.
The full additive subcategory on $s,r$ in $\C_B$ is an indecomposable
$\D=\cat{X}$-module category, with
\begin{equation}\label{eq:actionX}
 Xs\simeq r,\qquad Xr\simeq s\oplus r^{\oplus m},\qquad
 t^2=1+mt .
\end{equation}
The object $r$ has exactly $m$ distinct left
$A$-actions in this module category. Moreover
\[
 \frac{|B|}{t^2}=|\iEnd_{\C_B}(s)|\in\{1\}\cup[2,\infty).
\]
\end{cor}
\begin{proof}
The entry $(N_A)_{ss}=1$ permits only one column at $s$. Its entry at $r$
is one since $(N_A)_{rs}=1$. The $m$ map columns exhaust the remaining
contribution to $(N_A)_{rr}=m+1$. This proves \eqref{eq:extremal-matrices},
including the column description when $m=0$.

Now assume $m>0$.
Theorem~\ref{lem:gram} identifies the unit columns at $r$ with
the left actions. Split off the unit of $A$ and call the complement
$X$. Since $N_X=N_A-I$, the block \eqref{eq:two} gives the two
action formulas. Taking dimensions gives $|r|=t|s|$
and $t^2=1+mt$. Since $Xs$ is simple and tensoring a nonzero
object with $s$ is nonzero, $X$ is simple. As $t>1$, $A$ is
connected.

Projection onto the unit after multiplication gives a pairing
whose adjoint $A\to A^*$ is a nonzero right module map from the
simple regular module to the dual of the left regular module.
It is an isomorphism by equality of dimensions. Thus $X^*\simeq X$,
so stability under $X$ implies stability under $\D$. The two
simples lie in a single component since $Xs\simeq r$.

The simple regular module $r$ generates $\C_B$ under the $\C$-action
by free adjunction. Hence Lemma~\ref{lem:intdim} applies and gives
$|\iEnd_{\C_B}(s)|=|s|^2/|B|=|B|/t^2$. This connected algebra
has dimension one or at least two.
\end{proof}

\subsection*{Sharpness at zero}
In $\vct_{C_2}$, the category of $C_2$-graded vector spaces with
trivial associator, let $g$ be the nonidentity degree and take
$A=\one\oplus g$ with the group algebra multiplication, $B=\one$.
The algebra $A$ is connected, and multiplication has the graded
bimodule section
\[
 e_x\longmapsto \frac12\sum_{ab=x}e_a\otimes e_b
 \qquad(x\in C_2),
\]
where $e_x$ is the homogeneous group basis element. Every morphism
$A\to\one$ kills $e_g$, whereas a unital algebra map must preserve
$e_g^2=e_1$. Thus $m=0$, $d=1$ and $\lambda=2=f(0)$.

In fact every connected separable algebra of dimension two has
automorphism group $C_2$. Its complement to the unit has dimension
one, so it is a nontrivial invertible object $g$. The product on
$g\otimes g$ is nonzero, since otherwise $g$ would be a proper
right ideal of the simple regular module. As $g^2\not\simeq g$,
we must have $g^2\simeq\one$. Negating $g$ and fixing the unit
therefore gives an automorphism of order two, and
Theorem~\ref{main:A} bounds the group order by two.

\section{Extremal realizations in fusion categories}\label{sec:sharp}

Corollary~\ref{cor:extreme} gives $A\simeq\one\oplus X$ when
$\lambda=f(m)$ and $m>0$. We now reverse the construction. Starting
with such an algebra, we realize the $m$ leaves of the restriction
graph by constructing $m$ inequivalent bimodule structures on a
single simple right module. Table~\ref{tab:orders} includes the
case $m=0$ from Section~\ref{sec:gap}.

\begin{table}[!ht]
\caption{Attainment of the quadratic bound.}\label{tab:orders}
\centering\small
\renewcommand{\arraystretch}{1.05}
\begin{tabular}{@{}ccl@{}}
\toprule
$m$ & $\FP(A)$ & Source of the fusion rules \\
\midrule
$0$ & $2$ & Graded vector spaces $\vct_{C_2}$ \\
$1$ & $(3+\sqrt5)/2$ & Fibonacci category \\
$2$ & $2+\sqrt2$ & Even part of $\mathrm{SU}(2)_6$ \\
$3$ & $(5+\sqrt{13})/2$ & Haagerup category \\
$4$ & $3+\sqrt5$ & Generalized Haagerup for $C_4$ or $C_2^2$ \\
$5$ & $(7+\sqrt{29})/2$ & Haagerup--Izumi for $C_5$ \\
$6,8,10$ & $f(m)$ & Generalized Haagerup \cite{GI} \\
Odd $m\ge3$ & $f(m)$ & Cyclic Haagerup--Izumi \cite{GSY} \\
\bottomrule
\end{tabular}
\end{table}

\Needspace{10\baselineskip}
\subsection{An abelian group of invertible objects}
\begin{prop}\label{prop:HI}
Let $\C$ contain a finite abelian group $\Gamma$ of pairwise nonisomorphic
invertible objects and put $m=|\Gamma|$. Let $X$ be simple, with the
objects $Xg$ for $g\in\Gamma$ pairwise nonisomorphic and disjoint
from $\Gamma$. Suppose
\begin{equation}\label{eq:HI}
 X^2\simeq\one\oplus\bigoplus_{g\in\Gamma}Xg
\end{equation}
and let $A=\one\oplus X$ be a connected separable algebra.
Then there is a connected separable algebra $B$ in $\C$ with
\[
 \#\Maps(A,B)=m,\qquad
 \dim\Hom_{\C}(A,B)=m+1,\qquad |A|=f(m).
\]
\end{prop}

\begin{proof}
Put $t=|X|$. Then $t^2=1+mt$ and $1+t=f(m)$.

\smallskip\noindent
\emph{A simple left module fixed by $\Gamma$.}
The regular left module $A$ is simple. By free adjunction
\[
 \dim\End_A(A\otimes X)=[A\otimes X:X]=2,\qquad
 \dim\Hom_A(A,A\otimes X)=[A\otimes X:\one]=1,
\]
where the brackets denote multiplicities in $\C$. Semisimplicity
therefore gives
\[
 A\otimes X\simeq A\oplus\Zl,\qquad
 U\Zl\simeq\bigoplus_{g\in\Gamma}Xg
\]
for a simple left $A$-module $\Zl$, where $U$ forgets the left
$A$-action. For each $g\in\Gamma$, the simple module $\Zl\otimes g$ has
the same carrier as $\Zl$. It receives a nonzero map from $A\otimes X$
by adjunction, and no nonzero map from $A$. Thus $\Zl\otimes g\simeq\Zl$.
This is the left-module version of the fixed orbit calculation
in \cite[Proposition E.19]{GSY}.

\smallskip\noindent
\emph{An algebra on the sum of the invertibles.}
Choose left $A$-linear isomorphisms $\theta_g\colon\Zl\otimes g\to\Zl$,
with $\theta_1$ the unit isomorphism. For each $g,k\in\Gamma$ choose the
unique isomorphism $\mu_{g,k}\colon g\otimes k\to gk$ such that
\begin{equation}\label{eq:compatible}
 \theta_{gk}(\id_{\Zl}\otimes\mu_{g,k})
       =\theta_k(\theta_g\otimes\id_k)
\end{equation}
with the module associator understood. Existence and uniqueness
hold because the map from $\Hom_{\C}(g\otimes k,gk)$ to
$\Hom_A(\Zl\otimes(g\otimes k),\Zl)$ defined by the left side is a
nonzero map between one-dimensional spaces.

These products make $R=\bigoplus_{g\in\Gamma}g$ an associative unital
algebra. Indeed, tensoring the two candidate products of three
summands on the left with $\Zl$ and composing with $\theta_{gk\ell}$ gives
the same successive action by \eqref{eq:compatible} and coherence.
The resulting map on the one-dimensional morphism space is injective.
The unit follows in the same way from $\theta_1$. On the summand $\ell$
a bimodule section of multiplication is
\[
 \frac1m\sum_{gk=\ell}\mu_{g,k}^{-1}
 \colon \ell\longrightarrow \bigoplus_{gk=\ell}g\otimes k.
\]
Multiplication recovers the identity, and associativity identifies
the terms on multiplying either factor by a fixed group element,
reindexing the factorizations of $\ell$. Thus $R$ is separable,
and it is connected by construction. This choice of multiplication
absorbs the coherence scalars of the chosen $\theta_g$.

\smallskip\noindent
\emph{Counting actions.}
The maps $\theta_g$ give $\Zl$ the structure of an $(A,R)$-bimodule. For
each character $\chi\colon\Gamma\to\CC^\times$, the maps $\chi(g)\theta_g$
also satisfy \eqref{eq:compatible}. These $m$ bimodules are pairwise
nonisomorphic since every left $A$-linear automorphism of $\Zl$ is
scalar.

In $\C_R$ the two modules $R$ and $y=X\otimes R$ are simple
and nonisomorphic by free adjunction. Each constructed bimodule
restricts to $y$. Indeed its carrier contains $X$, so it receives
a nonzero right-linear map from $y$. This map is monic and the two
carriers have the same dimension. Since the simple regular module
$R$ generates $\C_R$, Lemma~\ref{lem:intdim} gives a connected
separable algebra $B=\iEnd_{\C_R}(y)$. The module equivalence
$\iHom_{\C_R}(y,-)\colon\C_R\to\C_B$ sends $y$ to $r=B_B$.
The $m$ bimodules therefore give distinct algebra maps $A\to B$.

Finally $g\otimes R\simeq R$ as right modules, by multiplication
on its summands. Thus \eqref{eq:HI} gives $X\otimes y\simeq
R\oplus y^{\oplus m}$. Writing $s$ for the image of $R$ in
$\C_B$, we recover the action from Corollary~\ref{cor:extreme},
\[
 X\otimes s\simeq r,\qquad X\otimes r\simeq s\oplus r^{\oplus m}.
\]
It follows that $\dim\Hom_{\C}(A,B)=\dim\Hom_B(A\otimes r,r)=m+1$.
The number $f(m)$ lies strictly between $m+1$ and $m+2$ for $m>0$.
By Theorem~\ref{main:A} the count cannot equal $m+1$, since that
would force $m+1=f(m)$. Thus there are exactly $m$ maps.
\end{proof}

\subsection{Families attaining the gap}
For every odd $m\ge3$, \cite[Theorem A(1) and Theorem 2.8]{GSY}
provides a complex Haagerup--Izumi category of Q-system type for
$\Gamma=\ZZ/m\ZZ$. Its fusion rules give \eqref{eq:HI}, and the
Q-system hypothesis gives exactly the connected separable algebra
on $\one\oplus X$ needed in Proposition~\ref{prop:HI}. Only the
existence assertion of that work is used here.

For $m=1,2$ use the $A_{k+1}$ fusion rules at $k=3,6$, respectively.
Write $V_0,\ldots,V_k$ for the simples of $\mathrm{SU}(2)_k$
and take its full even subcategory as $\C$. Put $X=V_2$. The algebra
$A=\iEnd_{\mathrm{SU}(2)_k}(V_1)\simeq V_1\otimes V_1^*$
is connected separable, with underlying object $\one\oplus X$
in $\C$. By fullness, the structure maps and a bimodule section
also lie in $\C$. For $k=3$, take $\Gamma=\{\one\}$, since
$X^2=\one\oplus X$.
For $k=6$, take $\Gamma=\{\one,V_6\}$, since
$XV_6=V_4$ and $X^2=\one\oplus X\oplus V_4$.
These identities follow from \cite[Section 1]{EM}.
Thus the bound of Theorem~\ref{main:A} is attained also at $m=1,2$.

For $m=4,6,8,10$ take the generalized Haagerup categories for
$C_m$ in Grossman--Izumi \cite[Examples 4.3--4.5]{GI}. The solutions
used there satisfy their equation (2.24), which implies the Q-system
condition (2.23) for $\one\oplus X$ in the published version.
Only these data enter the argument. In particular the numerical
calculations of modular data in those examples are unnecessary.
The group $C_2^2$ gives a second realization at $m=4$
\cite[Theorem 9.4]{Iz}. This completes Theorem~\ref{main:A}.

The cyclic construction of \cite[Definition 5.4 and Theorem 5.5]{SWY}
behaves differently in even order. The square of the distinguished
noninvertible contains the nontrivial involution in place of the
unit, and none of the noninvertible simples is self-dual.
This prevents direct application of Proposition~\ref{prop:HI}.

\section{Maximal targets and fiber functors}\label{sec:max}

\subsection{Restriction to one simple object}
At the absolute maximum we study the action of $\D=\cat{A}$ on
the regular module $r=B_B$. The absorption lemma works more generally
for a finite tensor category $\C$, a connected algebra $B$ and a
full tensor subcategory $\D$ closed under subquotients. In particular,
$r$ need not be simple.

In this setting $B_{\D}$ is the largest subobject of $B$ lying in
$\D$. It exists by finite length and closure under sums and
quotients. The unit and multiplication of $B$ restrict to $B_{\D}$
since the images of products of objects of $\D$ belong to $\D$.
Thus $B_{\D}$ is the largest subalgebra of $B$ in $\D$, and every
map from an object of $\D$ to $B$ factors uniquely through it.

\begin{lemma}[Absorption]\label{lem:absorb}
Suppose $V\otimes r$ belongs to $\add(r)$ in $\C_B$ for every
$V\in\D$, where $\add(r)$ consists of the summands of finite sums
of $r$. Then
\begin{equation}\label{eq:fiber}
 T(V)=\Hom_B(r,V\otimes r),\qquad
 T(V)\otimes T(W)\longrightarrow T(V\otimes W),\quad
 u\otimes v\longmapsto(\id_V\otimes v)u
\end{equation}
defines a fiber functor with $\dim T(V)=|V|$. There is an algebra
isomorphism $B_{\D}\simeq R_T$. For any algebra $A$ in $\D$ we have
\begin{equation}\label{eq:characters}
 \Hom_{\alg,\C}(A,B)\simeq\Hom_{\mathrm{alg}(\vct)}(T(A),\CC).
\end{equation}
\end{lemma}
\begin{proof}
Since $\End_B(r)=\CC$, maps between finite sums of $r$ are scalar
matrices. Splitting matrix idempotents shows $\add(r)\simeq\vct$,
with $r$ corresponding to $\CC$. For $V\otimes r\simeq r^{\oplus a}$
and $W\otimes r\simeq r^{\oplus b}$ the $ab$ composites of summand
inclusions in \eqref{eq:fiber} form a basis. The module associativity
and unit constraints give the tensor functor axioms.

The functor $V\mapsto V\otimes r$ is exact, since the forgetful functor
creates kernels and cokernels. Exact sequences with terms in $\add(r)$
split there by scalar matrix reduction. Hence $T$ is exact. Computing
dimensions in $\C$ gives $\dim T(V)=|V|$. In particular $T$ detects
nonzero objects and is faithful by exactness.

For $V\in\D$ we have natural identifications
\begin{equation}\label{eq:adj}
 \Hom_{\D}(V,B_{\D})\simeq\Hom_{\C}(V,B)
 \simeq\Hom_B(V\otimes r,r)\simeq T(V)^* .
\end{equation}
The last pairing is composition. More explicitly, a morphism
$a\colon V\to B$ corresponds to $u\mapsto \rho_a u$, using the formula
\eqref{eq:rho} also for ordinary morphisms. For $b\colon W\to B$,
associativity gives
\[
 \rho_{\mu_B(a\otimes b)}(\id_V\otimes v)u
 =\rho_a(\id_V\otimes\rho_b v)u=(\rho_a u)(\rho_b v).
\]
The scalars on the right are endomorphisms of $r$. The unit corresponds
to the identity scalar. Thus \eqref{eq:adj} identifies the product on
$B_{\D}$ with that on $R_T$, giving the algebra isomorphism and
\eqref{eq:characters}.
\end{proof}

In \eqref{eq:characters} and below, a category indicated on a space
of algebra maps specifies where the maps are taken. For a
finite-dimensional ordinary algebra $\Lambda$, the number of its characters
is at most $\dim \Lambda$, with equality precisely for a product of copies
of $\CC$. In fact the joint character map is surjective by the Chinese
remainder theorem, since distinct characters have distinct maximal
two-sided kernels. If $\Lambda$ is separable, equality is equivalent to
commutativity.

\Needspace{10\baselineskip}
\begin{theorem}[Recognition in a fusion category]\label{thm:rec}
Let $\C$ be fusion, $B$ connected, and at least one of $A,B$
separable. Put $\D=\cat{A}$. Then $m=\lambda$ if and only if
$B_{\D}\simeq R_T$ as algebras for a fiber functor $T$ on $\D$
with $T(A)$ a product of copies of $\CC$. For separable $A$ one
can equivalently require $T(A)$ to be commutative.

If both algebras are separable, $d=\lambda$ holds if and only if
$B_{\D}\simeq R_T$ for some fiber functor $T$, without a condition
on the multiplication of $T(A)$.
\end{theorem}
\begin{proof}
If $B$ is separable, $r$ is simple. Thus Proposition~\ref{prop:joint}
applies in both cases. When $m=\lambda$ it gives
$A\otimes r\simeq r^{\oplus m}$. When both algebras are separable
and $d=\lambda$, the same isotypy with $d$ copies follows from
Theorem~\ref{thm:gap}.

Isotypy persists under sums, summands and tensor products. Every
simple of $\D$ occurs in a nonnegative tensor power of $A$
\cite[Corollary F.7]{DGNO}. For completeness, the support $\Omega$ of
all such powers contains the unit and is closed under products.
For $Y\in \Omega$ let $N$ be its left fusion matrix, with columns
indexed by the input. The vector $v$ of simple dimensions is both
a left and a right eigenvector of eigenvalue $|Y|$ by rigidity.
The block $N_{\Omega^c,\Omega}$ vanishes. Evaluating $v_\Omega\tr (Nv)_\Omega$
using the two eigenvector equations gives
$v_\Omega\tr N_{\Omega,\Omega^c}v_{\Omega^c}=0$. Thus
$N_{\Omega,\Omega^c}=0$ by positivity.
Since $Y\otimes Y^*$ contains the unit, $Y^*\in \Omega$.

Lemma~\ref{lem:absorb} now supplies $T$. Conversely, if
$B_{\D}\simeq R_T$, adjunction gives $d=\dim T(A)=\lambda$ and
identifies algebra maps with the characters of $T(A)$. The character
criterion above applies, and tensor functors preserve separability.
\end{proof}

\Needspace{19\baselineskip}
\subsection{Generation inside a given target}
Call a connected algebra $B$ \emph{maximal for the count} if
$\#\Maps(A,B)=|A|$. Minimality among such targets will always refer
to inclusion of unital subalgebras.

\begin{theorem}\label{thm:min}
In the setting of Theorem~\ref{thm:rec}, suppose $m=\lambda$.
Then $B_{\D}$ is connected separable and
\begin{equation}\label{eq:regular}
 B_{\D}\simeq\bigoplus_{V\in\Irr(\D)} V^{\oplus |V|}
 \quad\text{as an object},\qquad |B_{\D}|=\FP(\D).
\end{equation}
It is the unique smallest subalgebra of $B$ maximal for the count.
For $n\ge0$ let $P_n$ be the sum of the images of the products
\begin{equation}\label{eq:products}
 A^{\otimes n}\xrightarrow{\,a_1\otimes\cdots\otimes a_n\,}
 B^{\otimes n}\xrightarrow{\ \mu_B^{(n)}\ } B,\qquad
 a_i\in\Maps(A,B),
\end{equation}
where the empty product is the unit. The least $n$ with $P_n=B_{\D}$
is the maximum, over simple $V\in\D$, of the distance from $\one$ to
$V$ in the directed fusion graph for left multiplication by $A$.
In particular it is at most $\rk(\D)-1$.
\end{theorem}
\begin{proof}
In the module category $\vct_T$ with action $V\triangleright W=T(V)\otimes W$
we have $R_T\simeq\iEnd_{\vct_T}(\CC)$ as algebras. This proves
connectedness and separability by semisimple module reconstruction.
The multiplicities in \eqref{eq:regular} follow from \eqref{eq:adj}.

The characters of $T(A)$ are a basis of $T(A)^*$. Their tensor
products form a basis of $T(A^{\otimes n})^*$, so \eqref{eq:products}
spans the space of all morphisms from $A^{\otimes n}$ to $B_{\D}$.
Consequently $P_n$ is exactly the sum of the isotypic components
of $B_{\D}$ whose simple types occur in $A^{\otimes n}$.
The graph distance is the first power in which a simple occurs.
Since $\one$ is a summand of $A$, all shorter paths can be prolonged
to length $n$. A shortest path has no repeated vertex, which proves
the bound.

All the maps factor through $B_{\D}$. Any subalgebra of $B$ attaining
the same count must already contain the images of every map, and
hence the images of every product. This gives minimality.
\end{proof}

\Needspace{10\baselineskip}
\begin{cor}\label{cor:min}
In the setting of Theorem~\ref{thm:rec}, fix $A$. The minimal
targets are the $R_T$ for fiber functors on
$\D$ taking $A$ to a product of copies of $\CC$. Their isomorphism
classes correspond bijectively to tensor isomorphism classes of these
functors on the fixed category $\D$. The action of $\Gal(R_T)$ on
$\Maps(A,R_T)$ by postcomposition is faithful.
\end{cor}
\begin{proof}
Each indicated $R_T$ attains equality by adjunction, and all minimal
targets arise this way by Theorem~\ref{thm:min}. A tensor isomorphism
induces an isomorphism of the right-adjoint algebras. Conversely an
algebra isomorphism identifies the pointed module categories
$(\D_{R_T},R_T)$ and $(\D_{R_{T'}},R_{T'})$. These reconstruct
$(\vct_T,\CC)$ and $(\vct_{T'},\CC)$. Formula~\eqref{eq:fiber}
recovers the tensor functors from the pointed actions. This is the
absorbing-monoid correspondence of \cite[Lemma 3.7]{MT} in right-module
conventions. Faithfulness follows from generation by the images.
\end{proof}

This proves Theorem~\ref{main:B}.
A nonintegral simple dimension in $\D$ precludes equality for every
target under consideration.

\subsection{Recognition of the regular function algebra}
In Section~\ref{sec:fixed} we will apply the following recognition
criterion in the fusion category of bimodules over a common base.

\begin{cor}[Maximal automorphism group]\label{cor:group}
Let $R$ be a connected separable algebra in a complex fusion
category, and put $G=\Gal(R)$. If $|G|=|R|$, then
\[
 (\cat{R},R)\simeq (\Rep(G),\CC^G)
\]
as tensor categories with a distinguished algebra, with the regular
translation action on the function algebra $\CC^G$.
\end{cor}
\begin{proof}
Every algebra endomorphism of $R$ is invertible. Apply
Theorem~\ref{thm:rec} with $R$ as both source and target.
We obtain a fiber functor $T$ on $\cat{R}$, with
$R\simeq R_T$ and $T(R)$ a product of copies of $\CC$.

Reconstruct this subcategory as $\Rep(L^*)$, the category of right
comodules of a finite-dimensional Hopf algebra $L$, with $T$ the
forgetful functor. By coinduction, $R_T\simeq (L^*)^*=L$ with the
convolution product and the
translation action $(u\cdot\varphi)(v)=\varphi(vu)$ for $u,v\in L^*$.
Hence $L$ is a function Hopf algebra on a finite group. Indeed the coproduct,
counit and antipode define a group law, identity and inverse on the
points of the finite set. It follows that $L^*$ is the corresponding
group algebra. The algebra automorphisms of the regular function
algebra are the translations commuting with the regular action.
They identify the group with $G$, using inversion to exchange the
two conventions for translation.
\end{proof}

\Needspace{12\baselineskip}
\section{Extremality forces semisimplicity}\label{sec:finite}

Let $\C$ be a finite tensor category over $\CC$. Here $\D=\cat{A}$
is the full tensor subcategory generated by $A$ under finite sums and
subquotients. Even for connected $B$ the module $r$ need not be
simple, so we use separability of $A$ in Proposition~\ref{prop:joint}.

\begin{theorem}\label{thm:finite}
Let $A$ be separable and $B$ connected in a finite tensor category
$\C$ over $\CC$. The following are equivalent.
\begin{enumerate}
\item $\#\Maps(A,B)=|A|$.
\item The category $\D$ is fusion and admits a fiber functor $T$
such that $B_{\D}\simeq R_T$ as algebras and $T(A)$ is commutative.
\end{enumerate}
In particular, if $A$ tensor-generates $\C$ and the upper bound
is attained, then $\C$ is fusion.
\end{theorem}

\begin{proof}
Assume (1). Proposition~\ref{prop:joint} implies
$A\otimes r\simeq r^{\oplus m}$. We extend this absorption property
to $\D$ and then show that the reconstructed Hopf algebra is
cosemisimple.

\smallskip\noindent
\emph{Step 1. Absorption by subquotients.}
Every object of $\D$ is a subquotient of a sum of nonnegative powers
of $A$ by \cite[Theorem A.1]{CEOT}. The category $\D$ is itself
a finite tensor category. To see the finiteness directly, present
$\C$ as the category of finite-dimensional left modules over an
ordinary finite-dimensional algebra $\Lambda$. Intersect the annihilator
ideals of the objects of $\D$ to obtain $I$. By finite dimensionality
a finite sum $M$ of objects of $\D$ has annihilator $I$. Evaluation on
a basis of $M$ embeds $\Lambda/I$ into a finite sum of copies of $M$.
Taking subobjects and quotients shows that $\D$ consists of all
finite-dimensional $\Lambda/I$-modules.

Let $P$ be projective in $\D$. It is also injective
\cite[Proposition 6.1.3]{EGNO}. A subquotient presentation of $P$
by a sum of powers of $A$ splits in two stages, first the quotient
by projectivity and then the inclusion by injectivity. Thus $P$ is a
summand of such a sum. Iterating the isomorphism for $A\otimes r$
gives $P\otimes r\in\add(r)$. This is the projective-generator
argument of \cite[Proposition 4.1]{GP}, applied to the action on a
possibly different regular module.

For $V\in\D$, tensoring a projective presentation with $r$ expresses
$V\otimes r$ as the cokernel of a morphism between sums of copies of
$r$. Since $\End_B(r)=\CC$, scalar matrix reduction shows that this
cokernel belongs to $\add(r)$. Lemma~\ref{lem:absorb} supplies the
fiber functor $T$ on $\D$ and the algebra $B_{\D}\simeq R_T$.
By \eqref{eq:characters}, $T(A)$ has as many characters as its
dimension, so $T(A)\simeq\CC^m$.

\smallskip\noindent
\emph{Step 2. The antipode on the generating coefficients.}
Reconstruct $\D$ as the category of finite-dimensional right
comodules of a finite-dimensional Hopf algebra $L$, with $T$ the
forgetful functor \cite[Theorem 5.3.12]{EGNO}. Write the coaction
on the point idempotents of $\CC^m$ as
\[
 e_j\longmapsto \sum_i e_i\otimes u_{ij}.
\]
For each $i$, the elements $u_{ij}$ in that row are orthogonal
idempotents summing to one, by multiplicativity and unitality.
Separability of $A$ supplies a colinear bimodule section of the
product. The only ordinary bimodule section on $\CC^m$ sends
$e_j$ to $e_j\otimes e_j$, since the left and right $e_j$-actions
select exactly that line. Its colinearity gives
\[
 u_{ij}u_{kj}=\delta_{ik}u_{ij}.
\]
In particular the coefficient matrix $\mathbf u=(u_{ij})$ satisfies
$\mathbf u\mathbf u\tr=I$. Its inverse is $(S_L(u_{ij}))$, where
$S_L$ is the antipode of $L$. Thus $S_L(u_{ij})=u_{ji}$, as in
\cite[Lemma 3.6]{Bic}.

The coefficients $u_{ij}$ generate $L$ as an algebra. Indeed the
coefficient space of a subquotient is contained in that of the
original comodule, by choosing bases adapted to subcomodules.
Tensor powers give products of coefficients. Apply this to the
regular comodule, whose coefficient space is all of $L$ by the
counit identity. Therefore $S_L^2=\id_L$. The Larson--Radford trace
criterion \cite[Corollary 7.18.10]{EGNO} applies because
$\operatorname{Tr}(S_L^2)=\dim L\ne0$ over $\CC$. Hence $L$ is
cosemisimple and $\D$ is fusion.

Conversely under (2) every algebra map from $A$ to $B$ factors through
$B_{\D}\simeq R_T$. By adjunction these maps correspond to the
characters of the commutative separable algebra $T(A)$.
Their number is $\dim T(A)=|A|$.
\end{proof}

This proves Theorem~\ref{main:C}.
The generation statement of Theorem~\ref{thm:min} applies inside
$\D$ also in Theorem~\ref{thm:finite}. In this setting $B_{\D}$ is
intrinsically a subobject of $B$. Its construction does not require a
splitting in the ambient category.

\Needspace{10\baselineskip}
\begin{cor}[Several sources]\label{cor:joint}
Let $A_1,\ldots,A_k$ be separable algebras in a finite tensor category
$\C$ over $\CC$, let $B$ be connected and put $\D=\cat{A_1,\ldots,A_k}$.
Then
\[
 \#\Maps(A_i,B)=|A_i|\quad(1\le i\le k)
\]
if and only if $\D$ is fusion and there is a single fiber functor
$T$ on $\D$ such that $B_{\D}\simeq R_T$ as algebras and all $T(A_i)$
are commutative. In this case products of at most $\rk(\D)-1$ maps
from the various $A_i$ have images spanning $B_{\D}$.
\end{cor}
\begin{proof}
Give $A=\bigoplus_i A_i$ the product algebra structure. It is
separable by taking the sum of the individual sections with values
in the diagonal summands of $A\otimes A$. A unital algebra map
$A\to B$ sends the units of the factors to orthogonal idempotents in
$\Hom_{\C}(\one,B)=\CC$ summing to one. Exactly one is nonzero,
so the map factors uniquely through one projection $A\to A_i$.
Consequently
\[
 |A|-\#\Maps(A,B)=\sum_i\bigl(|A_i|-\#\Maps(A_i,B)\bigr).
\]
Each summand is nonnegative by Proposition~\ref{prop:joint}.
Now $\cat{A}=\D$ and $T(A)$ is the product of the $T(A_i)$.
The equivalence follows from Theorem~\ref{thm:finite}, and the
product bound follows by applying Theorem~\ref{thm:min} inside
$\D$ and restricting each tensor factor to its chosen summand.
\end{proof}

\section{Fixed algebras and relative Galois theory}\label{sec:fixed}

Let $A$ be a connected separable algebra in a complex fusion
category $\C$. The fixed-point theorem and the Galois correspondence
in this section require neither a choice of target nor an extremal
count. The category need not be braided or unitary, and the algebras
need not be commutative.

For a connected separable base $P\subseteq A$ write
$\idx{A}{P}=|A|/|P|$ and let $\Aut_P(A)$ consist of the algebra
automorphisms fixing $P$ pointwise. Passing to $P$-bimodules lets
us apply the restriction-matrix principle over $P$. We will also
use this change of base to count extensions to $A$ of a given map
from $P$ to a connected separable target $B$.

\subsection{Algebras over a common base}
\begin{lemma}\label{lem:base}
Suppose $P\to A$ and $P\to B$ are maps of connected separable
algebras. Then $\E= {}_P\C_P$ is fusion and $A,B$ define connected
separable algebras in $\E$. The data \eqref{eq:data} in $\E$ are
\[
 \#\Hom_{\alg,P}(A,B),\qquad \dim\Hom_{P\text{-}P}(A,B),\qquad
 \idx{A}{P}=|A|/|P|,
\]
where $\Hom_{\alg,P}(A,B)$ consists of algebra maps commuting with the
specified maps from $P$.
\end{lemma}
\begin{proof}
The regular right $P$-module is simple and generates $\C_P$ under
the $\C$-action, so this module category is indecomposable. Its
category of bimodules with relative tensor product is fusion
\cite[Section 7.12]{EGNO}. The product of $A$ descends to
$A\otimes_P A$, with unit the given $P\to A$. A separability
section followed by the canonical quotient
$A\otimes A\to A\otimes_P A$ splits the new product as a bimodule
map. A $P$-bimodule map $P\to A$ is determined by its value on
the unit, so $\dim\Hom_{P\text{-}P}(P,A)=1$. The same reasoning
applies to $B$.

The description of maps follows from the universal property of
the relative tensor product. Finally an object $Y$ of $\E$ has
dimension $|Y|/|P|$ in $\E$, by the bimodule dimension formula
\cite[Exercise 7.16.9(i)]{EGNO}.
\end{proof}

For example, suppose $A$ is connected and attains the absolute
maximum with some connected separable target. Then $|A|$ divides
$\FP(\cat{A})$. Indeed, by Theorem~\ref{main:B} a map $A\to R_T$
is monic and $|R_T|=\FP(\cat{A})$. The ratio is the dimension of
$R_T$ as an $A$-bimodule and is therefore a rational algebraic
integer. See also \cite[Theorem 2.2]{Pal} for connected permutation
algebras.

\subsection{The fixed algebra as an internal end}
\begin{theorem}\label{thm:fixed}
For a connected separable algebra $A$ and $H\le\Gal(A)$, the algebra
$K=A^H$ is connected separable. One has
\begin{equation}\label{eq:fixed}
 |K|=\frac{|A|}{|H|},\qquad \Aut_K(A)=H .
\end{equation}
\end{theorem}
\begin{proof}
By independence $H$ is finite. The averaging idempotent
$|H|^{-1}\sum_{g\in H}g$ cuts out $K$, which contains the unit and
is closed under multiplication. We realize $K$ as the internal
end of $A$ over the crossed product
\[
 A\rtimes H=\bigoplus_{g\in H} A u_g .
\]
In element notation, the product and the right action on $A$ are
\begin{equation}\label{eq:skew}
 (a u_g)(b u_k)=a g(b)u_{gk},\qquad
 z\cdot(a u_g)=g^{-1}(za).
\end{equation}
For example, the product on the $(g,k)$-summand is
$\mu_A(\id_A\otimes g)$ into the $gk$-summand. Associativity and the
module axiom follow from the group law and the algebra automorphism
property.

To see separability, choose an $H$-invariant separability element
$e$ of $A$ by averaging under the diagonal action. Write
$e=\sum_i a_i\otimes b_i$ symbolically. A separability element of
$A\rtimes H$ is
\[
 e'=\frac1{|H|}\sum_{g\in H}\sum_i
             a_i u_g\otimes u_{g^{-1}}b_i .
\]
The inner sum means the image of $e$ under the two indicated
multiplications by the canonical morphisms $u_g\colon\one\to A\rtimes H$.
The product of $e'$ is the unit. Centrality for $A$ follows from
centrality of $e$, and centrality for $u_k$ follows by replacing
$g$ by $kg$ and using $(k\otimes k)e=e$. These verify the two
identities in the proof of Proposition~\ref{prop:orth}.

The summands $Au_g$ are simple as $A$-bimodules since their left
module is regular. They are pairwise nonisomorphic. Indeed every
left-linear map between the underlying regular modules is scalar,
and a nonzero scalar intertwines the twisted right actions only
for equal automorphisms. Every bimodule endomorphism of the regular
$A\rtimes H$-bimodule is therefore diagonal with scalar entries.
Left multiplication by the $u_k$ forces all entries to be equal.
Thus $\C_{A\rtimes H}$ is indecomposable. Otherwise the identity
module functor would split, and so would its representing bimodule
$A\rtimes H$.

The right $A\rtimes H$-module $A$ is simple by restriction to $A$.
A right $A$-linear map $V\otimes A\to A$ is left multiplication by
some $a\colon V\to A$. By \eqref{eq:skew} it intertwines the $u_g$
if and only if $g a=a$ for every $g\in H$. Composition corresponds
to multiplication in $K$. Thus we have an algebra isomorphism and,
by Lemma~\ref{lem:intdim}, the dimension formula
\[
 A^H\simeq\iEnd_{\C_{A\rtimes H}}(A),\qquad
 |A^H|=\frac{|A|^2}{|A\rtimes H|}=\frac{|A|}{|H|}.
\]
The same lemma gives connectedness and separability. Finally
$\Aut_K(A)$ contains $H$ and has order at most $\idx{A}{K}=|H|$ by
Lemma~\ref{lem:base} and Theorem~\ref{main:A}.
\end{proof}

\Needspace{12\baselineskip}
\subsection{The Galois case}
\begin{theorem}\label{thm:galois}
Let $P\subseteq A$ be an inclusion of connected separable algebras
and put $G=\Aut_P(A)$. The following are equivalent.
\begin{enumerate}
\item $|G|=\idx{A}{P}$.
\item $A^G=P$.
\item Inside $ {}_P\C_P$, the tensor subcategory generated by $A$
together with its distinguished algebra $A$ is tensor equivalent to
$(\Rep(G),\CC^G)$ with the regular translation action.
\end{enumerate}
Under these conditions $J\mapsto A^J$ is an inclusion-reversing
bijection from subgroups of $G$ to intermediate algebras. Its inverse
sends $P'$ to $\Aut_{P'}(A)$.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:fixed} gives $P\subseteq A^G$ and
\[
 \idx{A}{P}/|G|=\idx{A^G}{P}.
\]
This proves the equivalence of (1) and (2). Apply
Corollary~\ref{cor:group} in $ {}_P\C_P$ using
Lemma~\ref{lem:base} to deduce (3) from (1).
Conversely the regular function algebra in (3) has dimension $|G|$.

An intermediate algebra is a subalgebra in $ {}_P\C_P$ and belongs
to the subcategory generated by $A$ because the latter is closed
under subobjects. In the function algebra model a unital subalgebra
is the algebra of functions constant on the parts of a partition.
Indeed it is a finite-dimensional reduced commutative algebra and
its primitive idempotents are the indicators of the parts.
Invariance under left translation makes the part of the identity
a subgroup $J$ and the other parts its left cosets. These functions
are the fixed algebra for right translations by $J$. Those translations
are exactly the automorphisms fixing the subalgebra pointwise.
\end{proof}

\begin{cor}\label{cor:relative}
For a connected separable base $P\subseteq A$, either
$|\Aut_P(A)|=\idx{A}{P}$ or $|\Aut_P(A)|\le\idx{A}{P}/2$.
\end{cor}
\begin{proof}
Put $G=\Aut_P(A)$.
The quotient $\idx{A^G}{P}$ is the dimension of a connected algebra
in the fusion category $ {}_P\C_P$. If greater than one, it is at
least two since each simple has dimension at least one. This gives
the asserted gap.
\end{proof}

\begin{cor}\label{cor:cosine}
For a connected separable base $P\subseteq A$, the quotient
$\delta=\idx{A}{P}/|\Aut_P(A)|$ belongs to
\[
 \{4\cos^2(\pi/n):n\in\ZZ,\ n\ge3\}\ \cup\ [4,\infty).
\]
\end{cor}
\begin{proof}
Put $G=\Aut_P(A)$. Apply Theorem~\ref{lem:gram} to $A^G$ in $ {}_P\C_P$ with
target the tensor unit. The symmetric integral matrix with off-diagonal
blocks $F,F\tr$ and zero diagonal blocks has spectral radius
$\sqrt{\delta}$. All conjugates of $\sqrt{\delta}$ are therefore
real of absolute value at most $\sqrt{\delta}$. If $\delta<4$, a root
$z$ of $z^2-\sqrt{\delta}\,z+1=0$ is an algebraic integer all of whose
conjugates have modulus one. It is a root of unity since the minimal
polynomials of its powers have bounded degrees and bounded coefficients.
If $n$ is the order of $z^2$, then $\delta=2+z^2+z^{-2}$ is the
largest of its conjugates, so $\delta=2+2\cos(2\pi/n)$. Positivity
and $\delta<4$ exclude $n=1,2$.
\end{proof}

This is the usual index restriction below four, applied to the
fixed algebra relative to the base. For the subfactor setting see
\cite[Section 1]{JMS}.

\section{Symmetry-refined gaps}\label{sec:res}

\subsection{Extension of a fixed map}
Let $A,B$ be connected separable, $H\le\Gal(A)$ and $K=A^H$.
For a map $b\colon K\to B$
an extension is a unital algebra map $a\colon A\to B$ whose
restriction to $K$ is $b$.

\begin{prop}\label{prop:restrict}
Each nonempty fiber of restriction $\Maps(A,B)\to\Maps(K,B)$
is a free transitive $H$-set under precomposition. In particular
restriction induces an injection
\begin{equation}\label{eq:inject}
 \Maps(A,B)/H\ \lhook\joinrel\longrightarrow\ \Maps(K,B).
\end{equation}
\end{prop}
\begin{proof}
Precomposition is free by monicity of maps from $A$. For a fixed
$b$ regard $A$ and $B$ as algebras in $ {}_K\C_K$ via the inclusion
and $b$. Their algebra maps in this category are exactly the
extensions. Theorems~\ref{main:A} and~\ref{thm:fixed} bound their
number by $\idx{A}{K}=|H|$. One extension gives $|H|$ distinct
extensions by precomposition.
\end{proof}

\begin{cor}[Simultaneous extension]\label{cor:simult}
Let $P\subseteq A$ be connected separable and suppose $\idx{A}{P}=|G|$ for $G=\Aut_P(A)$.
If $b\colon P\to B$ extends to $a\colon A\to B$, then for every
subgroup $J\le G$ there is a bijection
\[
 G/J\longrightarrow\Hom_{\alg,P}(A^J,B),\qquad
 gJ\longmapsto(a\circ g)|_{A^J}.
\]
For $I\le J$ the restriction maps correspond to $G/I\to G/J$.
\end{cor}
\begin{proof}
Monicity and $\Aut_{A^J}(A)=J$ give injectivity. By
Lemma~\ref{lem:base} and Theorem~\ref{main:A} the target has at
most $\idx{A^J}{P}=|G|/|J|$ elements. The formula commutes with
restriction.
\end{proof}

\subsection{The deficit decomposition identity}
Of the $n$ maps $K\to B$, exactly $n-u$ extend to $A$.
Each has $h=|H|$ extensions by Proposition~\ref{prop:restrict},
so $q=m/h=n-u\in\ZZ_{\ge0}$.
Since $|K|=\lambda/h$ by Theorem~\ref{thm:fixed}, subtracting $q$
from $|K|$ proves the deficit decomposition identity
\eqref{eq:decomposition}.

\begin{proof}[Proof of Theorem~\ref{main:D}\textup{(\ref{main:D-gap})}]
If $n=|K|$, the difference on the left of
\eqref{eq:decomposition} is $u$. The values $u=0,1$ give the
first two alternatives. If $u\ge2$, then $\lambda/h\ge q+2\ge f(q)$.
If $n<|K|$, Theorem~\ref{main:A} gives $|K|\ge f(n)\ge f(q)$,
since $f$ is increasing. As $f(q)>q+1$, this proves exclusivity
and the claimed characterization of the second alternative.

For the assertion about $H$ in \textup{(\ref{main:D-class})}, apply
the inequality $\lambda-m\ge |H|$ for a positive difference
to the full group $\Gal(A)$. If $\lambda=m+h$ it follows that
$|\Gal(A)|\le h$, so $H=\Gal(A)$.
\end{proof}

For $q>0$, equality $\lambda=h f(q)$ is possible only when
$u=0$ and $|K|=f(n)$, since $f(q)<q+2$ and $f$ is strictly
increasing. Conversely these two conditions suffice. The group $H$
is again the full automorphism group, since $\lambda-m<2h$.
For $q=0$ the equality $f(0)=2$ also permits the case $n=|K|=2$
and $u=2$.

All the numerical bounds have relative versions. With a fixed
connected separable base $P$ and fixed algebra maps $P\to A,B$,
replace $m,d,\lambda$ by the data of Lemma~\ref{lem:base} and take
$H\le\Aut_P(A)$. The argument takes place in $ {}_P\C_P$ and its
fixed algebra is $A^H$ with the inherited map from $P$.

\subsection{Counting subalgebras of a prescribed type}
Let $b_A(B)$ denote the number of subalgebras of $B$ isomorphic
to $A$, counted as subobjects with their induced multiplications.

\begin{cor}\label{cor:subalgebras}
For $H=\Gal(A)$ and $K=A^H$, restriction identifies the
subalgebras with the extendible maps $K\to B$. Thus
$b_A(B)=q=m/|H|$ and
\[
 |K|=b_A(B),\qquad |K|=b_A(B)+1,\qquad\text{or}\qquad
 |K|\ge f(b_A(B)).
\]
\end{cor}
\begin{proof}
All maps are monic, so equal images correspond exactly to
$H$-orbits. Apply Proposition~\ref{prop:restrict} and the
alternatives of Theorem~\ref{main:D}\textup{(\ref{main:D-gap})}.
\end{proof}

For example, let $W=C_2^3\rtimes S_3$ act on three pairs by
independent flips and permutations of the pairs. Denote the
six-point set by $S$ and the subgroup flipping just the first
pair by $J$. In $\Rep(W)$ put $A=\CC^S$ and $B=\CC^{W/J}$.
The centralizer of $W$ on $S$ consists of the identity and the
simultaneous flip. Indeed, the stabilizer of a point fixes exactly
its pair, and an equivariant permutation is determined by that
point's image. Thus $|H|=2$. Of the six points, four are fixed
by $J$, giving four maps and exactly two subalgebras. The algebra
$K$ is the function algebra on the three pairs. Each pair gives a
map from $K$, and only the first pair gives a map which fails to
extend. This realizes $|K|=b_A(B)+1$.

Inside $\mathcal Z(\vct_W)$ the same example gives two copies of
the condensable algebra $A$ in $B$. Indeed, $\Rep(W)$ embeds
fully in degree one \cite[Example 8.5.4]{EGNO}, where these
connected commutative separable algebras have trivial twist.

\subsection{Prescribing the automorphism group}
\begin{lemma}\label{lem:external}
For algebras $A_i,B_i$ in complex fusion categories $\C_i$, $i=1,2$,
with the $B_i$ connected, external tensor product induces a bijection
\[
 \Maps(A_1,B_1)\times\Maps(A_2,B_2)
 \longrightarrow
 \Maps(A_1\boxtimes A_2,B_1\boxtimes B_2).
\]
\end{lemma}
\begin{proof}
Restrict a map on the right to $A_1\boxtimes\one$. Its space of
underlying morphisms is
$\Hom(A_1,B_1)\otimes\Hom(\one,B_2)$, so the restriction is
$a_1\boxtimes\eta_{B_2}$ for a unique $a_1$. The unit and product
identities give the same identities for $a_1$, since $\eta_{B_2}$
is monic. Similarly the other restriction determines $a_2$.
Multiplying the two inclusions in this order gives the identity of
$A_1\boxtimes A_2$. Thus the given map is $a_1\boxtimes a_2$.
Conversely every such pair defines an algebra map.
\end{proof}

\begin{proof}[The endpoint in Theorem~\ref{main:D}\textup{(\ref{main:D-sharp})}]
Fix a finite group $H$ of order $h$ and $q\in\mathscr S$.
Take a pair $A_0,B_0$ with $q$ maps and $|A_0|=f(q)$ from
Section~\ref{sec:gap} for $q=0$ or Section~\ref{sec:sharp} for $q>0$.
In $\C\boxtimes\Rep(H)$ put
\[
 A=A_0\boxtimes\CC^H,\qquad B=B_0\boxtimes\CC^H
\]
using the regular function algebra. Both algebras are connected
separable. The regular function algebra has $h$ endomorphisms,
all translations, and its space of equivariant linear endomorphisms
has dimension $h$. Lemma~\ref{lem:external} gives
$\Gal(A)\simeq\Gal(A_0)\times H$, and by Theorem~\ref{thm:gap}
$\dim\Hom_{\C}(A_0,B_0)=q+1$. Hence
\[
 m=hq,\qquad d=h(q+1),\qquad \lambda=h f(q).
\]
For $q>0$, the positive deficit bound for the full automorphism
group gives $|\Gal(A_0)|\le f(q)-q<2$, so $\Gal(A)\simeq H$.
For $q=0$ the product gives $C_2\times H$. If also $h=1$, every
source at this endpoint has dimension two and hence automorphism
group $C_2$ by Section~\ref{sec:gap}.

Suppose $q=0$ and $h>1$. To realize $H$ as the full group, let
$W=H^2\rtimes C_2$ act on $S=\{0,1\}\times H$ by independent
left translations in the two blocks and by the swap of the blocks.
Let $J$ be generated by this swap and take
\[
 A=\CC^S,\qquad B=\CC^{W/J}\qquad\text{in }\Rep(W).
\]
Both function algebras are connected separable by transitivity
and the equivariant diagonal section of multiplication.
A $W$-equivariant permutation is determined by the image of $(0,1)$.
The stabilizer of this point fixes exactly block zero, and
simultaneous right translations realize all $h$ choices. Pullback
along these translations identifies $\Gal(A)$ with $H$.
As $J$ has no fixed points and has $h$ orbits on $S$, we obtain
\[
 m=|S^J|=0,\qquad d=\dim(\CC^S)^J=h,\qquad \lambda=2h=h f(0).
\]
Here $K$ is the function algebra on the two blocks, so $n=u=0$.
Replacing $J$ by $H^2$ still gives $m=0$ but now both blocks
are fixed, realizing $n=u=2$ as well.
\end{proof}

\Needspace{18\baselineskip}
\section{Classification at the first gap}\label{sec:first}

We classify the $H$-action on $E$ at $\lambda=m+h$, proving the
first-gap assertions of Theorem~\ref{main:D}\textup{(\ref{main:D-class})}
and~\textup{(\ref{main:D-sharp})}.

For a subgroup $J\le H$ and a $J$-algebra $D$ write
\begin{equation}\label{eq:induction}
 \Ind_J^H D=\{\psi\colon H\to D:\psi(jk)=j\cdot\psi(k)
            \text{ for }j\in J,\ k\in H\}
\end{equation}
with pointwise operations and $(g\cdot\psi)(k)=\psi(kg)$, as for
$\CC^H$. For a projective $J$-module $V$, conjugation makes
$\End_{\CC}(V)$ an ordinary $J$-algebra.

\begin{theorem}\label{thm:first}
Assume $\lambda=m+h$. Then $h>1$ and
\begin{equation}\label{eq:equivariant}
 E\simeq (\CC^H)^{\times q}\times\Ind_J^H\End_{\CC}(V)
\end{equation}
as $H$-algebras, where $1\ne J\le H$ and $V$ is an irreducible
projective representation of $J$. The action of $g\in H$ on $E$
is conjugation by $g\otimes\id_B$. The first factor in \eqref{eq:equivariant}
is omitted for $q=0$.

Conversely, for every nontrivial finite $H$, integer $q\ge0$, nontrivial
$J\le H$ and irreducible projective $J$-module $V$, there are connected
separable algebras in a finite group representation category realizing
\eqref{eq:equivariant} with $\Gal(A)\simeq H$, $m=hq$ and
$\lambda=h(q+1)$.
\end{theorem}

\begin{proof}
\emph{Necessity.}
Theorem~\ref{main:A} excludes $h=1$. Conjugation preserves $E$
because $g\otimes\id_B$ twists the left action by $g$. By adjunction
an endomorphism of $\Free_A(r)$ is determined by its composite with
$\eta_A\otimes\id_B$. This identifies the conjugation action with
the action on the $A$-factor of $\Hom_B(r,A\otimes r)$. Therefore
\begin{equation}\label{eq:invdim}
 \dim_{\CC} E^H=\dim\Hom_B(r,K\otimes r)=|K|=q+1,
\end{equation}
since semisimplicity gives
$\dim\Hom_B(r,K\otimes r)=\dim\Hom_B(K\otimes r,r)$ and the
count on $K$ is maximal.

The scalar blocks indexed by the $r_a$ are permuted freely. Indeed
$\rho_a(g^{-1}\otimes\id_B)=\rho_{a\circ g^{-1}}$, so conjugation
transports the corresponding simple quotients by precomposition
with $g^{-1}$. Thus these blocks give $q$ copies of $\CC^H$.
They contribute $q$ to \eqref{eq:invdim}. Each additional orbit of
simple blocks contributes at least one dimension to $E^H$, from
the sum of its central idempotents. Consequently exactly one more
orbit occurs, and its invariant algebra is one-dimensional.

Choose a block $D=M_\ell(\CC)$ in this orbit and let $J$ be its
stabilizer. Sending an element $e$ of the orbit algebra to the function
$k\mapsto(k\cdot e)_D$, where the subscript denotes projection to $D$,
identifies this algebra with $\Ind_J^H D$. In fact equivariance
in \eqref{eq:induction} gives precisely the compatibility between
different representatives of the same coset $Jk$.
Thus $D^J=\CC$. By Skolem--Noether the action on $D$ is given by
conjugation by a projective representation on a space $V$ of
dimension $\ell$. It is irreducible since averaging a projection onto
any proper nonzero invariant subspace would give a nonscalar member
of $D^J$. Compare the description of indecomposable equivariant
semisimple algebras in \cite[proof of Theorem 2]{O}.

If $J=1$, then $\ell=1$ and $d=\dim_{\CC}E=m+h=\lambda$.
By Theorem~\ref{thm:gap}, $r$ is isolated in the action graph.
Every scalar block then comes from a map, contradicting the
existence of the additional orbit.
This proves \eqref{eq:equivariant} with $J\ne1$.

\smallskip\noindent
\emph{Realization.}
Fix $H,q,J,V$ as in the converse. Let
\[
 W=H^{q+1}\rtimes S_{q+1},\qquad
 S=\{0,\ldots,q\}\times H ,
\]
where the base group acts by independent left translations in
each block and the symmetric group permutes the blocks. Embed
$J$ in the factor for block zero. In $\Rep(W)$ take
\[
 A=\CC^S,\qquad B=\Ind_J^W\End_{\CC}(V).
\]
The first algebra is connected by transitivity, and the second by
$\End_{\CC}(V)^J=\CC$. Both are ordinary semisimple algebras, so averaging
a bimodule section of multiplication over $W$ proves separability.

The stabilizer of $(0,1)$ fixes exactly block zero, even for $q=0$
when $W=H$. A $W$-equivariant permutation is determined by the image
of $(0,1)$, and simultaneous right translations realize all $h$
choices. Pullback identifies $H$ with $\Gal(A)$ via
$(g\cdot a)(i,k)=a(i,kg)$.

Evaluation at the identity gives a bijection
\begin{equation}\label{eq:indmaps}
 \Hom_{\alg,\Rep(W)}(A,B)
 \simeq \Hom_{\alg,\Rep(J)}(\CC^S,\End_{\CC}(V)).
\end{equation}
The inverse sends $\varphi$ to $a\mapsto(w\mapsto\varphi(w\cdot a))$.
The point idempotents of $\CC^S$ decompose $V$ into a direct sum
of subspaces permuted by the projective $J$-action. Irreducibility
forces the nonzero subspaces to form one orbit. On block zero
every $J$-orbit is free. Such an orbit would require $\dim V\ge|J|$,
which is impossible because
$(\dim V)^2\le|J|$ by the decomposition of the twisted group algebra
of the multiplier of $V$. All other points are fixed by $J$ and
each gives one algebra map by evaluation followed by the scalar
inclusion. Thus $m=qh$ and $\lambda=(q+1)h$.

Finally, before imposing $W$-equivariance the bimodule endomorphisms
of $A\otimes B$ form the algebra $A^{\rm op}\otimes B$, acting by
right multiplication on $A$ and left multiplication on $B$.
As $A$ is commutative, taking $W$-invariants gives
\[
 E\simeq(A\otimes B)^W\simeq
       (\CC^S\otimes\End_{\CC}(V))^J .
\]
The last isomorphism evaluates at the identity and respects the right
translations by $H$. Block zero gives $\Ind_J^H\End_{\CC}(V)$.
Each other block gives $\CC^H$ since $\End_{\CC}(V)^J=\CC$.
\end{proof}

\begin{cor}\label{cor:range}
At $\lambda=m+h$ the possible values of $d-m$ are exactly those
in \eqref{eq:spectrum}. For cyclic $H$ they are the positive proper
divisors of $h$. In particular, a prime value of $h$ forces $d=m+1$.
\end{cor}
\begin{proof}
Taking dimensions in \eqref{eq:equivariant} gives
$d=\dim_{\CC} E=qh+[H:J](\dim V)^2$. For cyclic $J$, an eigenline
of a matrix representing a generator is invariant under the whole
projective action. Irreducibility gives $\dim V=1$. For cyclic $H$
the indices of nontrivial subgroups are precisely the stated divisors.
\end{proof}

\subsection{When can the linear bound still be attained?}

\begin{cor}\label{cor:p2}
Fix a nontrivial finite group $H$ of order $h$ and an integer $q\ge0$.
There is a realization with $\Gal(A)\simeq H$, $m=hq$ and
$d=\lambda=h(q+1)$ if and only if $H$ contains a subgroup
$C_p\times C_p$ for some prime $p$.
\end{cor}
\begin{proof}
By Corollary~\ref{cor:range} we need a nontrivial $J\le H$
with an irreducible projective module of degree $\sqrt{|J|}$.
Equivalently, $J$ is of central type, meaning that some
$\CC^\alpha[J]$ is a full matrix algebra \cite[Lemma 1.2]{GiS}.
For the two directions below, compare \cite[Corollary 3.4 and
Theorem 3.5]{GiS}, respectively.

Write $u_g$ for the twisted basis units and take $z\in J$ of
prime order $p$. Some $g\in C_J(z)$ must have $u_gu_z\ne u_zu_g$.
Otherwise the sum $\sum_k u_ku_z u_k^{-1}$ over representatives
of the left cosets of $C_J(z)$ in $J$ would be a well-defined
nonscalar central element. It is nonzero since the terms have
distinct supports. For such $g$ the units commute up to a scalar
whose order divides both $p$ and the order of $g$. Thus $p$ divides
the order of $g$, and $z\notin\cat{g}$ since powers of $u_g$
commute. The subgroup of order $p$ in $\cat{g}$ and the element $z$
generate a copy of $C_p\times C_p$.

Conversely, for $i\in\ZZ/p\ZZ$ and $\zeta$ a primitive $p$th
root of unity, $e_i\mapsto e_{i+1}$ and $e_i\mapsto\zeta^i e_i$
give a projective representation of $C_p\times C_p$ of degree $p$.
The shift permutes the distinct eigenlines of the diagonal operator
transitively, proving irreducibility.
\end{proof}

\Needspace{10\baselineskip}
\section{Further questions}\label{sec:further}

The companion paper \cite{QF} studies the rank-two action in
Corollary~\ref{cor:extreme}. We close with two questions about
maximal targets and restriction to fixed algebras.

\subsection{Minimal targets and coefficients}
Fix $A$ and suppose the absolute maximum is attained. How does
the Hopf algebra reconstructed in Theorem~\ref{thm:finite}, with
its distinguished coaction on $\CC^m$, vary with the minimal
target? Can one read the least length of products needed to
generate the target in Theorem~\ref{thm:min} from the coefficient
relations?

\subsection{Further gaps under symmetry}
For connected sources, which equivariant block algebras occur
when $\lambda=m+2h$ and the count on $A^H$ is maximal? Can one
describe them by projective representations of subgroups of $H$
as at the first gap in Theorem~\ref{main:D}\textup{(\ref{main:D-class})}?

\section*{Acknowledgements}
The author used OpenAI's ChatGPT and Codex to explore the problem,
develop and check the arguments, search the literature, and draft
and revise the manuscript.

\end{document}